\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\title{Counting Artin constituents and certifying algebraic cycles}
\author{Christopher D. Long}
\date{29 December 2026, revised 31 December 2026}
\hypersetup{pdftitle={Counting Artin constituents and certifying algebraic cycles},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\ql}{{\mathbf Q_\ell}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\gln}{\texttt{constantterm/gln}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}
\begin{document}
\maketitle
\begin{abstract}
For a smooth projective variety $X$ and a positive-genus curve $C$ over a number field, consider an invariant class modulo $\ell^a$ on $X$. Tensor it with one primitive vector in degree one on $C$. We compare the order of the original class modulo cycles over the ground field with the order of this tensor modulo reductions of integral strong coniveau. Their ratio divides a fixed integer independent of $\ell$, $a$ and the smooth sources. Over finite fields we obtain the same comparison at a fixed coefficient prime. The proof uses isogeny finiteness and a trace pairing. We also bound the dimension of Tate classes modulo cycles by a finite sum of Frobenius traces and a collection of independent cycles, using the Hasse--Weil and Riemann hypothesis results of \gln. The bound passes to generic fibres. A calculation on a fourth power of an elliptic curve recovers a known rank of twenty.
\end{abstract}

\section{Which finite representations need cycles?}

There are two questions about a proposed set of algebraic cycles. How many independent classes could still be missing? When does a relation in cohomology with finite coefficients yield an actual cycle? Sections~2--5 use a count of Artin constituents for the first question. Section~\ref{extract} answers the second for relations obtained from Picard torsion. Theorem~\ref{fixed} and Corollary~\ref{orders} there are independent of the analytic argument.

Let $Y$ be smooth projective of pure dimension $d$ over a number field $k$, let $0\le r\le d$, and put
\[
 V_\ell=H^{2r}_{\mathrm{\acute et}}(Y_{\bar k},\ql(r)),\qquad b=\dim V_\ell,\qquad
 A_\ell(k)=\im\big(\CH^r(Y)\otimes\ql\longrightarrow V_\ell\big).
\]
Fix an embedding into $\mathbf C$. Betti comparison identifies the rank $a(k)$ of this image with the rational Betti rank of the cycles over $k$, independently of $\ell$. Use $a(\bar k)$ for geometric cycles. A potential Tate vector is a vector of $V_\ell$ fixed by an open subgroup. The space of such vectors is the maximal finite-image subrepresentation, by taking a finite basis.

\paragraph{Multiplicity and poles.}
For every finite extension $L/k$ we use the number-field theorem of \cite{GL} in the following form. The composition multiplicity
\[
 m(L)=[V_\ell|_{G_L}:\mathbf1]
\]
is independent of $\ell$ and equals the pole order at $s=1$ of
$L(H^{2r}(Y_L),s+r)$, with order zero in the regular case.
Here $G_L$ denotes the absolute Galois group of $L$. In the notation of \cite{GL}, apply
\texttt{Results.words} for the local data and
\texttt{Results.hasse\_weil\_smooth\_proper} over $L$ in degree $2r$.
The definition of \texttt{IsVariety} permits geometric disconnection.
In \texttt{HasseWeilSerre} the same integer occurs for all coefficient primes.
The predicate \texttt{IsTateMultiplicity} uses \texttt{Occurs} for the inverse
$r$th cyclotomic power before twisting. It counts simple filtration steps over
$\overline{\ql}$. This gives the same count as over $\ql$, since a simple
module over $\ql$ becomes semisimple under scalar extension in characteristic
zero, and invariants commute with extension of scalars. The analytic
normalization is given in Section~\ref{analytic}. In general composition
multiplicity can exceed the dimension of the fixed space.

\paragraph{Relation to geometric coniveau.}
A class $v\ne0$ fixed over a finite extension defines a copy of $H^1(E)$
by $u\mapsto v\otimes u$ for any elliptic curve $E$ there.
Realizing that abstract representation by an abelian variety leaves the
algebraicity of the given embedding undecided.
The rational fixed-curve theorem \cite[Theorem 4]{Long} identifies
containment in geometric coniveau $r$ with algebraicity of $v$.
For an independent generic elliptic curve \cite[Theorems 1 and 5]{Long}
also controls ordinary support at finite levels. Here the curve is fixed,
the coefficient classes may exist at a single level, and the geometric
input in Section~\ref{extract} is the reduction of integral strong coniveau.
We obtain cycles over the ground field up to a uniform multiplier.
We recall the distinction between the two filtrations there.

\section{A bound valid after taking quotients}

\begin{theorem}\label{defect}
Let $W$ be any $G_k$-equivariant quotient of $V_\ell$. Suppose $a$ independent cycle classes over $k$ have been exhibited in $V_\ell$, and let $B$ be their image span in $W$. Then
\[
              \dim(W^{G_k}/B)\le m(k)-a .
\]
If $a=m(k)$ every invariant of every such quotient is the image of a combination of these cycles, simultaneously for all $\ell$ when independence is certified in Betti cohomology.
\end{theorem}
\begin{proof}
Let $D$ be the original span. Then $W/B$ is a quotient of $V_\ell/D$, whose trivial multiplicity is $m(k)-a$ by additivity. The space on the left injects into $(W/B)^{G_k}$, and every independent invariant uses a trivial composition factor. No exactness of taking invariants is needed. In particular even cycles killed on passing to $W$ count in $a$.
\end{proof}

\begin{corollary}\label{generic}
Let $K/k$ be finitely generated with $k$ algebraically closed in $K$. Spread a smooth projective $X/K$ of pure dimension to a smooth projective family over a smooth geometrically integral base $S/k$ with function field $K$, and take a smooth projective compactification $Y/k$ of the total space. Then
\[
 \dim\frac{H^{2r}_{\mathrm{\acute et}}(X_{\bar K},\ql(r))^{G_K}}
 {\im(\CH^r(X)\otimes\ql)}
 \ \le\ m_Y(k)-a_Y(k).
\]
If the right side vanishes, cycles on $Y$ restrict to generators. Any independent collection on $Y$ may replace $a_Y(k)$ for an upper bound.
\end{corollary}
\begin{proof}
By the global invariant cycle theorem \cite{CS,Del}, as in \cite[\S1.3.1]{Amb}, restriction maps $V_\ell(Y)$ onto the geometric monodromy invariants in the geometric generic fibre. This is the usual complex theorem after comparison and transport to a geometric generic point. The map is defined by restriction over $k$, hence is equivariant for the quotient $\pi_1(S)/\pi_1(S_{\bar k})=G_k$ on that space. The action of $G_K$ factors through $\pi_1(S)$ with surjective map to it. Apply Theorem~\ref{defect} and restrict cycles to the generic fibre. Enlarging the cycle span only improves the inequality.
\end{proof}

\begin{corollary}\label{equiv}
Rational Tate for all smooth projective varieties over finitely generated characteristic-zero fields at one fixed coefficient prime is equivalent to the following test. For every smooth projective pure-dimensional scheme over $\Q$ and every $r$, there exist $m(\Q)$ Betti-independent rational cycle classes defined over $\Q$. The test implies rational Tate at every prime over all these fields. Here rational Tate means surjectivity onto invariants with rational $\ell$-adic coefficients.
\end{corollary}
\begin{proof}
One may treat the open and closed parts of each dimension separately. In the forward direction use Moonen's theorem \cite{Moonen} on the global implication from Tate to semisimplicity. The multiplicity is then the dimension of invariants. Potential cycles giving invariant classes descend in the rational span by finite averaging. Conversely view any $Y/k$ as a scheme over $\Q$ by composition of structure maps, allowing geometric disconnection. Its cohomology is induced from $G_k$. Restriction of a semisimple representation to a finite-index subgroup remains semisimple by Clifford theory and passage to a normal core. Induction preserves semisimplicity by the same restriction argument and averaging a splitting. Thus one may semisimplify before induction, and Frobenius reciprocity identifies the trivial multiplicities. Cycles are unchanged, and independence is preserved by comparison on the conjugate components. Apply Corollary~\ref{generic} using the relative algebraic closure of $\Q$ as $k$.
\end{proof}

\section{One field for all Artin factors}
Let $L_\ell$ be the fixed field of the kernel on the sum of the finite-image simple factors in $V_\ell^{\ssm}$. Denote their total dimension by $m_*^{(\ell)}$.
\begin{theorem}\label{field}
The $L_\ell$ are one finite Galois extension $L_*/k$, and $m_*^{(\ell)}=m(L_*)=:m_*$. For every finite Galois $L/k$,
\[
      m(L)=m_*\quad\Longleftrightarrow\quad L_*\subset L .
\]
For any odd auxiliary prime $p$ the field $L_*$ lies in the field cut out by reduction modulo $p$ on any stable lattice of $V_p$. At $2$ use reduction modulo $4$. If inertia acts unipotently at each finite place for some coefficient prime away from that place, $L_*/k$ is unramified at all finite places. In particular for $k=\Q$ in this case $L_*=\Q$.
\end{theorem}
\begin{proof}
Semisimplify before restricting. A simple representation with nonzero $G_L$-fixed vectors for $L/k$ Galois is entirely fixed, since the fixed space is stable under $G_k$. Thus the maximum of $m(L)$ over finite Galois extensions is attained exactly by the fields containing $L_\ell$. These are the same for all $\ell$ by the multiplicity theorem.

Intersect a stable composition filtration with a lattice. Each filtration step is saturated in the lattice by construction, so an element congruent to the identity induces the same congruence on every lattice subquotient. A finite-order matrix congruent to one modulo $p$ for odd $p$, or modulo $4$ for $p=2$, equals one. Indeed raising to a positive exponent prime to $p$ preserves the minimum valuation of the difference from one, and a $p$-th power increases it by exactly one in this range. Finally a unipotent finite-order operator in characteristic zero is trivial. The last assertion uses Minkowski's discriminant bound.
\end{proof}

This describes the field for just the Artin factors. It is contained in the connectedness field, since the identity component of an algebraic monodromy group acts trivially on every finite-image subquotient. Serre's connectedness field controls the full component group, a related stronger setting \cite{LP}. The argument above only uses multiplicities over extensions.

\begin{corollary}\label{geo}
If $a$ independent geometric cycle classes on $Y$ are known, the space of potential Tate vectors modulo the entire geometric cycle span has dimension at most $m_*-a$ at every prime. Equality $a=m_*$ proves algebraicity over every finite extension, with descent of fixed classes by averaging.
\end{corollary}
\begin{proof}
The space of potential Tate vectors has finite image and is semisimple, so its dimension is at most the total dimension of the Artin factors. It contains the geometric cycle span. Independence can be checked after a common finite extension of definition.
\end{proof}

\paragraph{A geometric test using reductions.}
Compare the bounded-complexity theorem of Br\"unjes and Serp\'e \cite[Theorem 3.7]{BS} for a fixed rational class. We allow the classes to vary and test a rank at one finite coefficient field.
Suppose for infinitely many distinct finite places of good reduction there are $m_*$ codimension-$r$ supports on the geometric special fibre, given by equations of uniformly bounded degrees in a fixed embedding. Assume they support $m_*$ independent classes, one on each, at one fixed finite coefficient field $\mathbf F_p$ away from the residue characteristic, independent also after passage to the torsion-free integral lattice modulo $p$ (use cycle lifts). Then $a(\bar k)=m_*$.

Indeed pass to a smooth proper model on an open arithmetic base. In degree $2r$ purity after removing the loci of codimension $>r$ shows the images from supports are spanned by the codimension-$r$ component classes, even with finite coefficients. These classes lift integrally. For clarity one can work in the finite locally constant sheaf of reductions of the free quotient of integral cohomology. Smooth proper base change and specialization identify the integral modules with torsion and the coefficient sequences on geometric fibres. Thus this sheaf is the quotient of the image of integral reduction in finite cohomology by reduced integral torsion. It can equally be formed using an image from a sufficiently high finite level, by the coefficient sequences and the fixed torsion exponents in degrees $2r$ and $2r+1$.

Parameterize the supports by bounded tuples of equations, choosing at most the dimension of the space of forms in each degree, and impose codimension at least $r$. Mark the finite classes. Vanishing on the open complements is constructible by finite-coefficient duality and constructibility of compactly supported direct images, as in \cite[Section 6]{Long}. Indeed, on each stratum pair the restriction with the compactly supported cohomology of the smooth open complement in complementary degree. Extension by zero followed by the trace pairing on the projective fibre computes this pairing. Both the compactly supported direct image and its map to the proper direct image are constructible and commute with passage to geometric fibres. Perfect duality over $\mathbf F_p$ detects vanishing. Independence in the indicated locally constant quotient is constructible as well. The image on the arithmetic base is constructible and infinite, hence contains its generic point. On the geometric generic fibre the component cycles therefore span at least $m_*$ dimensions modulo $p$ in the free lattice, hence at least that many rationally. Apply Corollary~\ref{geo}. The uniform bound and the torsion proviso are essential to this argument.

\paragraph{An elliptic version at a single precision.}
For the preceding test, fix one coefficient prime $p$. In each of the infinitely many good geometric fibres in characteristics different from $p$, allow $m_*$ classes of degree $2r$ whose reductions in the torsion-free lattice modulo $p$ are independent. More precisely, take reductions of integral classes, with independence measured in the quotient just described. For each, ask only that its product with one nonzero degree-one class modulo $p$ of an independent generic elliptic curve have codimension-$r$ support with uniformly bounded degree over the generic point of the curve. The curves and vectors may vary. Then all potential Tate classes on $Y$ are algebraic at every prime.

Indeed \cite[Theorem 1]{Long} gives the same bound for the degree of a support downstairs. A projective set of total degree at most $D$ has set-theoretic equations of degrees at most $D$. To separate an exterior point from an integral component of dimension $e$, project to $\mathbf P^{e+1}$ from a general centre whose span with the point misses the component. The projection of the component is finite onto a hypersurface of degree at most its degree. Pull back and multiply over the components. For a hypersurface use its equation directly. The full projective space needs no equations. Apply the preceding test. Here the rank condition replaces a tower of precisions for an individual class. Only this elliptic version requires the companion support bound.

\section{A finite trace bound}\label{analytic}
We give the constants because a bound with an unspecified error cannot certify a rank. Work over the field at which $m$ is sought, with absolute conductor $C$, degree $N=b[k:\Q]$ and $q_v$ the residue cardinality. We use the following normalization of \cite{GL} with $m=m(k)$ and $L(s)=L(H^{2r}(Y),s+r)$.
\[
 \Xi(s)=[s(s-1)]^m C^{s/2}\prod_{j=1}^{N}\Gamma_{\mathbf R}(s+\mu_j)L(s),
 \quad L(s)=\prod_{v,i}(1-\alpha_{vi} q_v^{-s})^{-1},
 \quad \Gamma_{\mathbf R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
Here $\Xi$ is entire of order at most one, satisfies $\Xi(s)=\pm\Xi(1-s)$ and has all zeros on $\Re s=1/2$. The local polynomials are real, with at most $b$ roots in the reciprocal-root convention and $|\alpha_{vi}|\le1$. At good primes use geometric Frobenius divided by $q_v^r$. For type $(a,2r-a)$ the complex gamma shift is $r-\min(a,2r-a)$. Splitting $\Gamma_{\mathbf C}(s)=\Gamma_{\mathbf R}(s)\Gamma_{\mathbf R}(s+1)$ gives $0\le\mu_j\le r+1$. The real middle-type shifts are $0,1$. These are the clauses \texttt{Factors.gamma}, \texttt{IsCompleted}, \texttt{IsAnalytic} and \texttt{IsLFunctionOfCohomology} in \cite{GL}. In particular the zero condition concerns the completion including the polynomial. Since the other factors are regular and nonzero at $1$, the pole order there is exactly $m$. We require only an upper bound on $\log C$. In the example we use the Artin conductor clause with the standard local interpretation.

Put $\phi(x)=(1-|x|)_+$, $A=\int_{\mathbf R} e^{x/2}\phi(x)\,dx=8(\cosh(1/2)-1)$ and $F_T(x)=(\phi(x-T)+\phi(x+T))/2$. Write
\[
 P_T=2\sum_v\sum_{j\ge1}\frac{\log q_v}{q_v^{j/2}}
           \Big(\sum_i\alpha_{vi}^j\Big) F_T(j\log q_v),
 \qquad M_T=A(e^{T/2}+e^{-T/2}).
\]
The sum runs over finite places and positive powers. For $T>1$, it uses only norms of powers between $e^{T-1}$ and $e^{T+1}$. Let
\[
 B_r=\log\big((1+(r+3/2)/2)/\pi\big)+0.72,
 \quad R_T=N\frac{e^{-(T-1)/2}}{1-e^{-2(T-1)}} .
\]
\begin{theorem}\label{tent}
For $T>1$ one has
\[
 \boxed{\quad
 \frac{P_T-\log C-N B_r+P_0}{M_T+2A}
 \ \le m\le\
 \frac{P_T+R_T+\log C+N B_r-P_0}{M_T-2A}.
 \quad}
\]
Thus an upper endpoint below $a+1$, together with $a$ independent cycles over the field of computation, proves the conclusion of Theorem~\ref{defect}. For potential classes use a field containing $L_*$ and geometric cycles. Omitted local terms can be enclosed using $|\sum_i\alpha_{vi}^j|\le b$.
\end{theorem}
\begin{proof}
Write $\widehat F(t)=\int_{\mathbf R}F(x)e^{itx}\,dx$. For the zeros $1/2+i\gamma$ with multiplicities put $Z_T=\sum_\gamma\widehat F_T(\gamma)$. The explicit formula in this normalization is
\[
 Z_T=mM_T+F_T(0)\log C+G_T-P_T ,
\]
where $G_T$ is a sum over $h=1/2+\mu_j$ of
\[
 F_T(0)(\psi(h/2)-\log\pi)
 +2\int_0^\infty\frac{(F_T(0)-F_T(x))e^{-hx}}{1-e^{-2x}}\,dx
\]
and $\psi=\Gamma'/\Gamma$. To check conventions, integrate the logarithmic derivative of $\Xi$ against $\int F_T(x)e^{(s-1/2)x}\,dx$ on a vertical line to the right of one and subtract the reflected line. Reflection doubles the right integral. The two polynomial factors give $mM_T$, the conductor gives $F_T(0)\log C$, and the Dirichlet series gives $-P_T$. For the gamma terms insert
\[
 \psi((s+\mu)/2)-\psi(h/2)
 =2\int_0^\infty\frac{e^{-hx}(1-e^{-(s-1/2)x})}{1-e^{-2x}}\,dx .
\]
Fourier inversion gives the stated expression. This is the classical explicit formula \cite{Booker,W}. One can first use smooth even convolution approximations. For smooth tests the transforms decay faster than any power on fixed strips, and the order bound gives horizontal sides with polynomial logarithmic derivative by the Hadamard product, choosing heights at inverse-polynomial distance from zero ordinates. For the tents the transforms are $O((1+|t|)^{-2})$, summable over zeros by the order bound. Convolution by nonnegative smooth even approximate identities preserves this domination and the Lipschitz bound needed at zero in the integral.

Now $\widehat F_T(t)=\cos(Tt)(\sin(t/2)/(t/2))^2$. Reality of $\gamma$ gives $|Z_T|\le Z_0$. For $T>1$, $-R_T\le G_T\le0$ since $F_T$ has mass $1/2$ on the positive half-line. For the central tent the term for $h$ is
\[
 \psi(h/2)-\log\pi+
 2\sum_{j\ge0}\frac{1-e^{-(h+2j)}}{(h+2j)^2}.
\]
The term at $j=0$ is at most $2/h$. Absorb this using the digamma recurrence and use $\psi(x)\le\log x$ for $x>0$ (Jensen's inequality for the gamma density). The remaining sum is at most $2/(h+2)^2+1/(h+2)\le0.72$ by integral comparison. Thus $G_0\le N B_r$. Inserting $Z_0\le 2Am+\log C+N B_r-P_0$ gives both bounds.
\end{proof}

The interval contracts for fixed data as $T$ grows. Indeed $|P_T-m M_T|\le Z_0+R_T$. Even when bad primes are omitted their total uncertainty in the shifted sum tends to zero, as each contributes only a bounded number of powers. The central sum needs only bounded enclosures. This computes the integer given conductor and local bounds. It does not supply the missing algebraic cycles.

\section{Twenty classes on a fourfold}
Take $E/\Q$ given by $y^2+y=x^3-x^2$, and $Y=E^4$, $r=2$. This is the conductor-eleven curve $X_1(11)$ \cite{Fisher}. The model has $\Delta=-11$, $c_4=16$, whence good reduction off $11$ and multiplicative reduction there. Inertia away from the coefficient characteristic is unipotent on $H^1$ and hence on $H^4(Y)$. Theorem~\ref{field} gives $L_*=\Q$. The representation has dimension $\binom84=70$. Wild inertia is trivial at $11$ and the tame drop is at most $70$, so $\log C\le70\log11<168$.

At a good prime set $a_p=p+1-\#E(\mathbf F_p)$, $u_0=2$, $u_1=a_p$, $u_j=a_pu_{j-1}-pu_{j-2}$. The normalized degree-four trace at $q=p^j$ is
\[
                6+12u_j^2/q+u_j^4/q^2 .
\]
These terms correspond to two, one or zero degree-two factors. For every single good Frobenius there are at least $\binom42^2=36$ eigenvalues one after twisting, by taking two eigenvalues of each type among the four copies of $H^1$.

Use $T=\log65536$. For each odd good prime one can compute
$a_p=-\sum_{x\bmod p}(\frac{1+4x^2(x-1)}p)$, and $a_2=-2$.
We checked the counts against the coefficients of
$\eta(z)^2\eta(11z)^2$ \cite[\S2.2.3]{Serre}.
The accompanying \texttt{verify.py} checks these coefficients by Euler's pentagonal
identity, encloses logarithms to absolute error below $2\cdot10^{-24}$
and bounds square roots by integer square roots after scaling. Summing
with outward rounding gives
\[
 5222.82574450 < P_T^{\rm good} < 5222.82574451 .
\]
There are $13550$ contributing good prime powers. Only $11^5$ can contribute among the bad powers, with absolute contribution $<1$. Also $P_0\ge0$ since only $2$ contributes, $R_T<1$, $B_2<0.6$ and $A>49/48$. Thus
\[
              m_*\ <\ \frac{5223+1+1+168+42}
              {(49/48)(256+1/256-2)}\ <\ 21.
\]

Let $D_i$ be the origin divisor in coordinate $i$ and $B_{ij}$ the diagonal divisor in coordinates $i,j$ minus $D_i+D_j$. Use
\[
 D_iD_j\ (i<j),\qquad D_k B_{ij}\ (i<j,\ k\notin\{i,j\}),\qquad
 B_{12}B_{34},\quad B_{13}B_{24}.
\]
The first six and next twelve occupy separate K\"unneth components. In each copy choose a symplectic pair $x_i,y_i$. The diagonal is $(x_i-x_j)(y_i-y_j)$ by pullback under subtraction. The two final products are independent, as the coefficient with $x$ in slots $1,3$ and $y$ in $2,4$ isolates the first, and slots $1,2$ for $x$ isolate the second. The script also computes the intersection rank modulo five. Corollary~\ref{geo} proves that these classes span all potential Tate vectors at every $\ell$.

Both Tate assertions in this example are known \cite[Theorems 1.3 and 1.4(i)]{LZ}. Serre's open image theorem and the invariants of the standard two-dimensional representation give another proof, since $j(E)=-4096/11$ is nonintegral. The point of this example is a finite check with ample room for spurious single-prime eigenvalues. The approach works with any source of independent cycles.

\paragraph{Transport to other fourfolds.}
Let $F$ be finitely generated over $\Q$. If a smooth projective geometrically integral fourfold $X/F$ admits a dominant morphism $f:E^4_{\bar F}\to X_{\bar F}$, then all its potential degree-four Tate classes are generated by pushforwards of the twenty displayed cycles. Indeed descend $f$ and a given potential class to a finite extension of $F$ on which the class is fixed. The Galois action on the constant source then has the image of an open subgroup of $G_{\Q}$, by regularity over the relative algebraic closure of $\Q$. Pull back, apply the calculation and push forward, dividing by $\deg f$. For an invariant class average the resulting expression. This argument requires an actual morphism, since resolving a rational map can introduce further classes.

\section{Uniform extraction of cycles at finite level}\label{extract}
There is a second route which supplies actual correspondences. For varying sources we use two uniformity theorems of \cite{GL}. Fixed targets will only require classical isogeny finiteness. Let $A$ be an abelian variety of dimension $g$ over a number field $L$ of absolute degree $d$, with $g>0$. Write $A[n]$ for geometric torsion, $n>0$. Set
\[
       c_g=\operatorname{ack}(6,g+9),\quad B=(c_g d)^{c_g},
       \qquad D(g,d)=B^2(2g)^{4g^2},
\]
where $\operatorname{ack}$ is the Ackermann function in the normalization of \cite{GL}. The argument works for any common bound $B$ below.
\begin{enumerate}
\item[(S)] For any $G_L$-stable subgroup $H\subset A[n]$ there exist $u\in\operatorname{End}_L(A)$ and $1\le N\le B$ with $NH\subset u(A[n])\subset H$.
\item[(C)] The absolute discriminant of the regular trace pairing on $\Lambda=\operatorname{End}_L(A)$ is at most $B$.
\end{enumerate}
These are the portions of \texttt{AbelianUniformBounds.galois} and \texttt{.coleman} used here. For (S) choose the same abelian variety twice in the cited Galois theorem and take the \texttt{Subgroups} clause. For (C) take the ground-field ring in the stated finite list and its order condition. See \cite{Rem} for the surrounding uniformity questions.

\begin{lemma}\label{lift}
Let $n=\ell^a$, $R=\Z/n$, and let $H\subset A[n]$ be stable under $G_L$. There is a positive integer $M\le D(g,d)$ by (S) and (C) such that for each $P\in H$ and linear functional $\lambda:A[n]\to R$ there is $z\in\Lambda$ satisfying
\[
 z(A[n])\subset H,\qquad
 \Tr(\alpha z\mid A[n])=M\lambda(\alpha P)
 \quad(\alpha\in\Lambda).
\]
In fact $M=N\Delta$ with $N$ from (S) and $\Delta$ the absolute determinant of the ordinary trace pairing on $\Lambda$ on Tate modules.
\end{lemma}
\begin{proof}
Write $T=T_\ell A$. The ordinary matrix trace on $T$ gives a pairing $(x,y)\mapsto\Tr(xy)$ on $\Lambda$, integral and independent of $\ell$ by comparison with integral homology. Its absolute discriminant $\Delta$ is positive and at most $B(2g)^{4g^2}$. Indeed $\Lambda_{\Q}$ is semisimple by complete reducibility up to isogeny. Over $\mathbf C$ write it as $\prod_i M_{s_i}(\mathbf C)$. On the faithful homology representation each simple module occurs $t_i\ge1$ times, with $\sum_i s_i t_i=2g$. The regular representation uses multiplicities $s_i$, so the ratio of discriminants is $\prod_i(t_i/s_i)^{s_i^2}$, giving the bound.

Take $u,N$ from (S) and choose $Q\in A[n]$ with $uQ=NP$. Solve for $w\in\Lambda$ such that
\[
        \Tr(\beta w\mid A[n])=\Delta\lambda(\beta Q)
               \quad(\beta\in\Lambda).
\]
Indeed lift the functional on a $\Z$-basis to integers and apply the signed adjugate of the integral trace matrix, with sign chosen to give the absolute determinant. Reduction gives the required identity even when $\ell\mid\Delta$. Set $z=uw$ and test with $\beta=\alpha u$. This proves the assertion without lifting a Galois-equivariant splitting.
\end{proof}

Fix $n=\ell^a$ with $a\ge1$ and write $R=\Z/n$. Let $X/L$ be smooth projective of pure dimension $d_X$, $0\le r\le d_X$, and let $C/L$ a smooth projective geometrically connected curve of genus $h>0$. Put $Y=X\times C$, $U=H^1(C_{\bar L},R(1))=J_C[n]$ for $J_C=\operatorname{Pic}^0(C)$. Let $f_i:T_i\to Y$ be finitely many proper maps over $L$ with $T_i$ smooth projective geometrically integral of dimension $d_X+1-r$. Write $J_i=\operatorname{Pic}^0(T_i)$, $J=\prod_i J_i$. Via Kummer $J_i[n]\subset H^1(T_{i,\bar L},R(1))$. Denote by $I_n$ the image of
\[
       J[n]\xrightarrow{\ \Gamma=\sum_i f_{i*}\ }
                          H^{2r+1}(Y_{\bar L},R(r+1)).
\]

\begin{theorem}[Varying sources]\label{extractth}
Let $b_j\in H^{2r}(X_{\bar L},R(r))^{G_L}$ for $1\le j\le t$ with $t\ge1$, and put $g=th+\dim J$. If for $x_j\in U$ and a positive integer $q$
\[
                   q\sum_{j=1}^t b_j\otimes x_j\in I_n,
\]
then there is a single $1\le M\le D(g,d)$ such that every contraction
$Mq\sum_j\lambda(x_j)b_j$, $\lambda\in U^\vee=\operatorname{Hom}_R(U,R)$, is represented by an integral geometric cycle modulo $n$. In particular one primitive vector suffices for $t=1$, including at $\ell=2$. No compatible lifts or saturation of the image are assumed.
\end{theorem}
\begin{proof}
In $A=J_C^t\times J$ use the subgroup
\[
 H=\{(v_1,\ldots,v_t,y):\ \Gamma y=q\sum_j b_j\otimes v_j\}\subset A[n].
\]
It is stable by invariance of the $b_j$ and contains a point $P=(x_1,\ldots,x_t,y)$ by the assumed membership in $I_n$. Apply Lemma~\ref{lift} with the functional $\lambda$ on the first copy, extended by zero. Write $\iota_1$ for inclusion of that copy and $p_j$ for projection to copy $j$. For each choice of $\lambda$ the resulting maps $a_j=p_j z\iota_1$ satisfy
\[
 \Tr(a_j\mid U)=\Tr(\iota_1 p_j z\mid A[n])=M\lambda(x_j).
\]
Writing $v:J_C\to J$ for the remaining component of $z\iota_1$ gives
$\Gamma v(w)=q\sum_j b_j\otimes a_j(w)$ for every $w\in U$.

Each component of $v$ is induced geometrically by a line bundle on $C\times T_i$. Pull a normalized Poincar\'e bundle back via the pointed Abel map followed by that component. Its action on degree-zero divisors sends $[x]-[o]$ to the difference of the two fibre classes.

Here is a check of compatibility on $H^1(1)$ valid in either characteristic for $n$ invertible. Work geometrically. If $\dim T_i>1$, restrict to a smooth complete intersection curve in $T_i$. Weak Lefschetz gives injectivity in degree one, and restriction commutes with the divisor action by proper base change and the projection formula. A point target has zero first cohomology. For two curves normalize the components of a divisor representing the bundle. Constant projections give zero on degree one. For each remaining component the action is pullback followed by pushforward along finite maps of smooth curves. Kummer identifies this with pullback followed by norm on Picard torsion. Indeed, for a separable map one checks trace against norm on the finite \'etale open, which suffices by injectivity of restriction on $H^1$. For a purely inseparable map pullback is an isomorphism on prime-to-characteristic cohomology and both composites with pullback multiply by the degree. Factoring a finite map gives the assertion.
Push the divisors by $1\times f_i$ and sum. This gives a codimension-$(r+1)$ correspondence from $C$ to $Y$ inducing $\Gamma v$.

Apply the integral degree-one projector $\Delta_C-[o]\times C-C\times[o]$ on both curve factors. Their cohomology is free and the degree-one pairing is perfect over $R$, so the resulting tensor is determined by the displayed action, even with torsion on $X$. Intersect with the diagonal on the two curve factors and push to $X$. The contraction is the negative trace. Indeed a term $s\otimes b\otimes t'$ acts by $w\mapsto(\int_C w s)b\otimes t'$ and contracts to $(\int_C s t')b=-(\int_C t's)b$, suppressing twists. Negate the cycle to obtain the assertion.
\end{proof}

\begin{theorem}[Fixed target]\label{fixed}
Fix $X,C,r$ over a number field $k$. There is an integer $M_0>0$ depending only on these data and $k$ such that every contraction of Theorem~\ref{extractth} with $M=M_0$ is represented by an integral cycle \emph{over $k$} modulo $n$, for all $n=\ell^a$ and all primes $\ell$. We impose no numerical upper bound on $M_0$. Here the classes $b_j$ must be invariant over $k$, but the maps and smooth sources may vary arbitrarily over $\bar k$. This assertion uses no results from \gln.
\end{theorem}
\begin{proof}
Expand in an $R$-basis of $U$ to reduce to $t=2h$ with invariant coefficients. Indeed the new coefficients are scalar combinations of the $b_j$. The basis itself need not be invariant. The subgroup of
$H^{2r+1}(Y(\mathbf C),\Z(r+1))$ generated by the images of integral $H^1(1)$ under \emph{all} the allowed geometric maps is finitely generated, as the ambient group is. Choose finitely many maps generating this subgroup and a finite extension $L/k$ defining them. Enlarge $L$ once to give $C$ and the chosen $T_i$ rational base points. Their images suffice at every $n$ for $I_n$ taken over all maps. Indeed the reduction of integral $H^1(1)$ is precisely $\operatorname{Pic}^0[n]$ by comparison and Kummer. One way to see this is to take inverse limits of $\operatorname{Pic}[ \ell^a]$ under multiplication by $\ell$. The finite N\'eron--Severi torsion contributes zero in the limit and the Tate module of $\operatorname{Pic}^0$ surjects onto each torsion level. Reduction commutes with proper pushforward. No assertion that reduction fills the whole finite-coefficient cohomology is needed.

Now $A=J_C^{2h}\times J$ is fixed over $L$. Faltings' finiteness theorem \cite{Falt} gives only finitely many $L$-isomorphism classes of quotients $A/H$ by stable torsion subgroups. Follow the quotient argument of Zarhin \cite[Corollary 3.5(ii) and Section 8]{Zar}. Choose one $L$-isogeny from $A$ to each representative and let $N_0$ be the least common multiple of their degrees. For the quotient $\pi:A\to A/H$ with $H\subset A[n]$, write $[n]=\pi'\pi$. Then $\pi'((A/H)[n])=H$, since lifting a point via $\pi$ gives the inclusion and dividing each element of $H$ by $n$ gives the reverse. For a chosen isogeny $s:A\to A/H$, its kernel is killed by $N_0$, so $s$ has an inverse up to $[N_0]$ over $L$. Hence $s(A[n])$ contains $N_0(A/H)[n]$. This proves (S) with $u=\pi's$ and $N=N_0$. The integral trace determinant $\Delta$ is fixed and nonzero by the argument of Lemma~\ref{lift}. All correspondences in the proof of Theorem~\ref{extractth} for these sources are defined over $L$, including the normalized Poincar\'e bundles and the curve projectors. The multiplier $N_0\Delta$ gives cycles over $L$. Push them down to $k$. Pulling their classes back to $\bar k$ gives a sum over embeddings of $L$ over $k$. Each desired contraction is a scalar combination of $G_k$-invariant classes, so the sum multiplies it by $[L:k]$. Take $M_0=[L:k]N_0\Delta$.
\end{proof}

\begin{corollary}[Finite fields]\label{ff}
For $k$ finite and a fixed $\ell\ne\operatorname{char} k$, the same assertion as Theorem~\ref{fixed} holds with $M_0$ also allowed to depend on $\ell$. Take reduced Picard varieties throughout.
\end{corollary}
\begin{proof}
Generate the sum of the integral images in the finitely generated $\Z_\ell$-module $H^{2r+1}(Y_{\bar k},\Z_\ell(r+1))$. Select finitely many maps as before. Kummer gives the same reduction statement at this $\ell$. Descend to a finite extension $L/k$ and use \cite[Corollary 3.5(ii)]{Zar} directly for (S), since stable subgroups of prime-to-characteristic torsion descend. For the trace pairing, $\Lambda\otimes\ql$ is semisimple and acts faithfully on $T_\ell A\otimes\ql$ by Tate's theorem. After scalar extension to $\overline{\Q}_\ell$ all simple modules thus occur with positive multiplicity, giving a nondegenerate trace pairing. Take $\Delta$ to be the power of $\ell$ generating the determinant ideal in $\Z_\ell$. The adjugate construction works over $\Z_\ell$ after removing a unit, then one lifts the resulting coordinates modulo $n$ to integers. The divisor argument above applies with $n$ invertible. As before choose $L$ at the outset so that all base points exist and include the factor $[L:k]$ on descent.
\end{proof}

\subsection{Orders modulo cycles and strong coniveau}
Let $k$ be a number field or a finite field, and take $n=\ell^a$ invertible in $k$. Write $I_n^{\rm all}$ for the sum of the geometric images above over all choices of sources. It is exactly the reduction in finite cohomology of
\[
 \widetilde N^r H^{2r+1}(Y_{\bar k},\Z_\ell(r+1)),
\]
the integral strong coniveau group generated by proper pushforwards from smooth projective sources of codimension $r$ in the sense of dimension difference. Indeed, larger differences give negative source degree, and reduction on the degree-one sources gives precisely Picard torsion as in Theorem~\ref{fixed}. For the distinction from ordinary geometric support see \cite{BO,SS}. We do not replace this image with the full finite-coefficient coniveau group.

\begin{corollary}[Comparison of orders]\label{orders}
For $b\in H^{2r}(X_{\bar k},R(r))^{G_k}$ and a primitive $x\in U$ (part of an $R$-basis) let
$\ell^{s}$ be the order of $b$ modulo the image of $\CH^r(X)$, and
$\ell^{e}$ the order of $b\otimes x$ modulo $I_n^{\rm all}$. Then
\[
                   e\le s\le e+v_\ell(M_0),
\]
with the constants of Theorem~\ref{fixed} and Corollary~\ref{ff}.
In particular, for fixed $X,C,r$ over a number field the two orders agree at every level outside a finite set of primes, even for classes without invariant integral lifts.
\end{corollary}
\begin{proof}
For each geometric component $Z$ of a codimension-$r$ cycle on $X$ choose a smooth projective alteration $T\to Z$ of degree prime to $\ell$ by Gabber's theorem \cite[Theorem 2.1]{SS}. Push the pullback of $x$ on $T\times C$ to $X\times C$. The class belongs to $I_n^{\rm all}$ since the pullback comes from Picard torsion. By the projection formula it equals $[Z]\otimes x$ times the degree, a unit in $R$. This gives $e\le s$. Choose a functional taking $x$ to one, and use the fixed-target assertion with $q=\ell^e$. It puts $M_0\ell^e b$ in the cycle image over $k$, giving the other inequality.
\end{proof}

\paragraph{Singular supports.}
Suppose the tensor $\sum_j b_j\otimes x_j$ is supported on a pure codimension-$r$ set $Z\subset Y_{\bar L}$ with resolutions as above, each $T_i$ resolving one component. Assume that off $S$ of codimension at least $r+1$ in $Y$ these resolutions identify the components with disjoint smooth pieces. Write $D_i=f_i^{-1}(S)$ with reduced structure. Suppose for each $i$ an integral intersection matrix of curves against the prime divisors in $D_i$ is square of nonzero determinant $\delta_i$, taking $1$ for no divisors. Let $q_0$ be the least common multiple of $|\delta_i|$ and $q_1$ the least common multiple of the exponents of $\operatorname{NS}(T_{i,\bar L})_{\rm tors}$. Then the geometric image hypothesis holds with $q=q_0q_1$.

Indeed on the complement of $S$ take a supported lift and use purity. The obstruction to extending the resulting degree-one class from $T_i-D_i$ belongs to the kernel of
\[
      H^2_{D_i}(T_i,R(1))\longrightarrow H^2(T_i,R(1)).
\]
The source is free over $R$ on the prime divisors by purity and removal of codimension at least two. Pairing with the curves and applying the adjugate kills the obstruction by $q_0$. After extension, multiplication by $q_1$ puts the Kummer classes in $J_i[n]$. Push forward and compare off $S$. There is no remaining difference since $H^{2r+1}_S(Y,R(r+1))=0$. For a support of dimension at least three smooth except at isolated hypersurface double points with smooth projective tangent quadrics, blow up those points. The strict transform is smooth along each exceptional quadric by smoothness of the projectivized tangent cone. The exceptional divisor restricts to $\mathcal O(-1)$ there. Lines on the disjoint geometric quadrics give the diagonal matrix $-I$. This removes $q_0$ even with arbitrarily many nodes.

\paragraph{Precision.}
Fix $\ell$ and take reductions $b_n$ of an integral invariant class $b$.
Then $b$ is rationally algebraic if and only if there exist primitive $x_n$ and positive integers $q_n$ with $q_n b_n\otimes x_n\in I_n^{\rm all}$ and $a-v_\ell(q_n)$ unbounded.
Indeed Corollary~\ref{orders} bounds the order exponent of $b_n$ modulo cycles by $v_\ell(M_0q_n)$ whenever the image condition holds. In integral cohomology modulo the $\Z_\ell$-span of cycles over $k$, the image of $M_0q_n b$ is then divisible by $\ell^a$, by injectivity of the coefficient map before quotienting. A nonzero free coordinate contradicts this divisibility. Conversely, for a rationally algebraic class one fixed power of $\ell$ clears denominators and annihilates any torsion discrepancy. Apply the first inequality of Corollary~\ref{orders}. The same argument works over finite fields at fixed $\ell$.

For varying data Theorem~\ref{extractth} gives the sufficient single-level condition $\ell>qD(g,d)$ for geometric algebraicity of each contraction if the image hypothesis holds with the maps defined over $L$.
\section{Limits and attribution}
Analytic Tate ranks, explicit formulae, the field of connected monodromy, and the global invariant cycle argument are established themes \cite{Tate,Booker,LP,Amb}. Our calculation combines a pair of translated tents with the quotient bound and the field determined by trivial multiplicities. We claim no priority for the elliptic example or for the general strategy of comparing poles to cycles.

Given an arbitrary $Y$, the missing assertion is a lower bound of $m_*$ on the rank of its geometric cycle span, or a different argument covering the actual potential vectors. A nonsplit extension of two trivial representations has a one-dimensional fixed space. This explains the possible loss in using composition multiplicities. Corollary~\ref{equiv} uses Moonen only in passing from universal rational Tate to the numerical test. No argument here resolves the unrestricted Tate conjecture in characteristic zero or the independent positive-characteristic problem.

\paragraph{Preparation.}
The author used OpenAI assistance for drafting, mathematical review, literature searches and checks. Contact via
\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}.

\end{document}